\documentclass[12pt,letterpaper]{article}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{graphicx,booktabs,placeins}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\allowdisplaybreaks[1]

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}
\newcommand{\dd}{\mathrm d}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\round}{\mathcal R}
\newcommand{\diag}{\operatorname{diag}}
\hypersetup{pdftitle={Nonlinear Wave Limits of Reversible Finite-State Cellular Automata},pdfauthor={Zhenyu Sun},pdfsubject={Reversible cellular automata and semilinear wave equations}}

\title{\fontsize{16.5}{20}\selectfont\mbox{Nonlinear Wave Limits of Reversible Finite-State Cellular Automata}}
\author{Zhenyu Sun\thanks{\href{mailto:sunzhenyu@neuq.edu.cn}{sunzhenyu@neuq.edu.cn}}}
\affil{\small School of Mathematics and Statistics, Northeastern University at Qinhuangdao}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We study reversible cellular automata that approximate one-dimensional semilinear waves. For mesh width $h$ we fix a time step $\tau=\nu h$ with $0<\nu<1$ and denote the field spacing by $\delta$. With either of two Taylor initializations, sufficiently large registers and sufficiently small $h^2+\delta/\tau^2$, the field error in discrete $H^1$ and the staggered velocity error in discrete $L^2$ are $O(h^2+\delta/\tau^2)$ on each fixed interval of smooth existence for locally Lipschitz forces. A common spacing gives second-order accuracy for every such problem if and only if $\delta=O(h^4)$. We characterize the one-step propagation radius of the full local matrix algebra by first and mixed differences of the modular force. Rounding the two edge forces separately preserves a one-cell bound that joint rounding can violate. For symmetric initial data and two fields with quartic couplings differing by $2\varepsilon$, we prove that the antisymmetric response divided by $\varepsilon$ converges to the first variation as $h$ and $|\varepsilon|$ tend to zero, provided $\delta=o(\tau^2|\varepsilon|)$ and the solutions satisfy uniform smoothness bounds. Numerical experiments compare the integer dynamics with an exact traveling wave and with Fourier approximations of the coupled equations.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:introduction}

Consider a string whose displacement at each site is an integer multiple of a fixed spacing $\delta$. A second-order wave equation suggests storing the current displacement and its last increment. A force depending only on the current displacements changes the increment by an integer. Adding the new increment to the displacement completes the step. Subtracting these two contributions in reverse order recovers the initial registers, even in arithmetic modulo $N$. Two choices in this construction have different consequences. The location of each rounding operation affects the support of local operators. The spacing $\delta$ determines which solutions the registers can resolve.

The continuum equation is
\begin{equation}
 \partial_t^2 U-\partial_x^2 U+f(U)=0,
 \qquad U:(\mathbb R/\ell\mathbb Z)\times[-\tau_0,T]\longrightarrow\mathbb R^s,
 \label{eq:intro-pde}
\end{equation}
where $f:\R^s\to\R^s$ is locally Lipschitz and $\ell$ is the spatial period. For fixed $0<\nu<1$, we take $\tau=\nu h$, with $h=\ell/J$. For $U\in C^4$, assume $h^2+\delta/\tau^2$ is sufficiently small and use the initial data and register range of Theorem~\ref{thm:finite-alphabet-wave-convergence}. Then the physical field $W^n=\delta Q^n$ and increment $P^n=Q^n-Q^{n-1}$ satisfy
\begin{equation}
 \max_{0\le n\tau\le T}
 \left(\|W^n-S_hU(t_n)\|_{1,h}
 +\left\|\frac{\delta P^n}{\tau}-S_hU_t(t_n-\tau/2)\right\|_h\right)
 \le C_T\left(h^2+\tau^2+\frac{\delta}{\tau^2}\right).
 \label{eq:intro-bound}
\end{equation}
Here $t_n=n\tau$, $S_hw=(w(jh))_j$, and the two norms are the discrete $H^1$ and $L^2$ norms. The field spacing controls the error in acceleration through $\delta/\tau^2$. Even a spatially constant force can repeat the same rounding error at every step. Theorem~\ref{thm:sharp} uses this observation to prove that second-order accuracy for every smooth problem with a common spacing requires $\delta=O(h^4)$, even when each problem has its own error constant.

The memory construction goes back to work on reversible cellular automata~\cite{ToffoliMargolus1987,ToffoliMargolus1990,Kari2018}. It also underlies reversible integer methods in molecular dynamics and celestial mechanics~\cite{LevesqueVerlet1993,EarnTremaine1992,ReinTamayo2018}. For wave propagation the discrete Laplacian has norm of order $h^{-2}$. Estimating it as a Lipschitz perturbation would lose uniform control as $h$ tends to zero. We include it in the discrete energy and use the strict Courant condition to control both stored levels~\cite{Strikwerda2004,HairerLubichWanner2006}.

A related motivation comes from 't~Hooft's study of deterministic automata and fields~\cite{tHooft2016,tHooft2013Duality}. His free massless recurrence motivates the use of traveling waves at Courant number one. Appendix~\ref{sec:free} determines exactly which periodic integer data give bounded motion at this endpoint. At smaller Courant numbers we study the classical field limit and, separately, the action of the permutation unitary on local operators. This distinction matters because a change of basis configuration can propagate farther than a diagonal observable~\cite{ArrighiNesmeWerner2017}. In the language of quantum cellular automata~\cite{SchumacherWerner2004,Arrighi2011,Farrelly2020}, we determine the exact one-step radius of a kick followed by an onsite drift.

The coupled example brings out a second precision scale. When the rule is invariant under species exchange, equality of both initial registers across the two species persists at every step. Changing their quartic couplings by opposite amounts $\pm\varepsilon$ can generate an antisymmetric continuum field of size $O(|\varepsilon|)$. Dividing~\eqref{eq:intro-bound} by $|\varepsilon|$ overestimates the effect of spatial discretization on this small field. We prove a separate energy estimate in the antisymmetric variable and test it by refining the mesh and reducing $|\varepsilon|$ together.

\section{Finite-state reversibility and causal propagation}
\label{sec:reversibleca}

\subsection{Classical observables and the full operator algebra}

Let $\Lambda$ be a finite connected graph, with graph distance $d$, and let
$\Sigma$ be a finite alphabet.  The periodic lattices used below are
special cases.  For $R\subseteq\Lambda$, write
$R^{(a)}=\{x:d(x,R)\leq a\}$ and
$\mathcal N_a(x)=\{x\}^{(a)}$.  The configuration space and its Hilbert
space representation are
\begin{equation*}
 \Omega=\Sigma^{\Lambda},\qquad
 \cH=\ell^2(\Omega)=\bigotimes_{x\in\Lambda}\ell^2(\Sigma).
\end{equation*}
A bijection $\mathsf F:\Omega\to\Omega$ defines the permutation unitary
$U_{\mathsf F}\ket{\omega}=\ket{\mathsf F(\omega)}$.  For a set of sites $R$, define
\begin{equation*}
 \cA_R=\mathcal B\!\left(\bigotimes_{x\in R}\ell^2(\Sigma)\right)
       \otimes I_{R^c},
 \qquad
 \mathcal D_R=\{M_f:f:\Omega\to\mathbb C
                  \text{ depends only on }\omega|_R\},
\end{equation*}
where $M_f\ket{\omega}=f(\omega)\ket{\omega}$.  Thus
$\mathcal D_R$ is the algebra of classical, diagonal observables and
$\cA_R$ also contains operators that change basis configurations.
The full operator algebra may have a larger dependence neighborhood than its diagonal subalgebra~\cite{ArrighiNesmeWerner2017}.
A map has classical dependence radius at most $r$ if its output at each site $x$ is determined by the input on $\mathcal N_r(x)$.

Since $U_{\mathsf F}^{-1}M_fU_{\mathsf F}=M_{f\circ\mathsf F}$, a classical radius $r$ gives
\[
 U_{\mathsf F}^{-n}\mathcal D_R U_{\mathsf F}^{n}
 \subseteq \mathcal D_{R^{(nr)}}\qquad(n\ge0).
\]
Any two diagonal observables commute, even after evolution by different numbers of steps. To detect dependence at another site one can commute the evolved observable with a local permutation of the basis there. To bound the support of every operator one must also follow these permutations.

\subsection{Two reversible shears}

Let $N\ge2$, $s\ge1$, $G=(\mathbb Z_N)^s$ and $\Sigma=G\times G$. Each site has a field register
$Q_x\in G$ and an increment register $P_x\in G$.
For arbitrary functions $\mathcal G_x$ depending only on
$Q|_{\mathcal N_r(x)}$, define the two shears
\begin{align}
 K:(Q,P)&\longmapsto(Q,P+\mathcal G(Q)),\nonumber\\
 D:(Q,P)&\longmapsto(Q+P,P),\qquad \mathsf T=D\circ K.
 \label{eq:structuralkickdrift}
\end{align}
All arithmetic in this subsection is in $G$. The functions may be specified by rounding or arbitrary finite tables.

\begin{proposition}[Reversibility and time reversal]
\label{prop:structuralinverse}
The map $\mathsf T$ is a bijection, with inverse
\begin{equation}
 Q=Q'-P',\qquad P=P'-\mathcal G(Q).
 \label{eq:structuralinverse}
\end{equation}
Both $\mathsf T$ and $\mathsf T^{-1}$ have classical radius at most $r$.  Moreover,
\begin{equation}
 \mathcal J(Q,P)=(Q-P,-P),\qquad
 \mathcal J^2=I,\qquad \mathcal J\mathsf T\mathcal J=\mathsf T^{-1}.
 \label{eq:structuralreversal}
\end{equation}
The finite-state dynamics preserves counting measure and is
represented by a permutation unitary whose eigenvalues are roots of
unity.
\end{proposition}

\begin{proof}
The drift equation gives $Q=Q'-P'$ on each site.  Evaluating
$\mathcal G$ on this recovered field gives the second equation in
\eqref{eq:structuralinverse}.  These equations define a two-sided inverse
and use at most the stated neighborhood.  To establish the reversal
identity, change onsite coordinates to
$(q,w)=(Q,Q-P)$.  In these coordinates,
\begin{equation}
 \widehat{\mathsf T}(q,w)=(2q-w+\mathcal G(q),q).
 \label{eq:memoryrecurrence}
\end{equation}
The swap $S(q,w)=(w,q)$ satisfies
$S\widehat{\mathsf T} S=\widehat{\mathsf T}^{-1}$, as direct substitution shows.
Transforming $S$ back to $(Q,P)$ gives $\mathcal J$ in
\eqref{eq:structuralreversal}.  A bijection of a finite set preserves
counting measure.  Its cycles give permutation blocks with eigenvalues
$\exp(2\pi i k/m)$ for cycle lengths $m$, proving the final claim.
\end{proof}

Along a trajectory $P^n=Q^n-Q^{n-1}$. In these variables time reversal exchanges the two stored field levels.

\subsection{An exact radius for local operators}

For $a\in G$ let $\iota_y a$ denote the configuration supported at $y$ with value $a$ there. Define
\[
 \Delta_y^a g(Q)=g(Q+\iota_y a)-g(Q).
\]
A first difference detects dependence on a site. A mixed difference detects whether the effect of changing one site depends on the value at another.

\begin{theorem}[One-step operator radius]\label{thm:radius}
For the rule $\mathsf T$ in~\eqref{eq:structuralkickdrift}, the least $p$ for which
$U_{\mathsf T}^{-1}\cA_R U_{\mathsf T}\subseteq\cA_{R^{(p)}}$ for all $R$ is
\begin{equation}\label{eq:radius}
 p=\max\bigl(\{0\}\cup
 \{d(x,y):\Delta_y^a\mathcal G_x\ne0\}\cup
 \{d(y,z):\Delta_z^b\Delta_y^a\mathcal G_x\ne0\}\bigr).
\end{equation}
Each set ranges over all sites and increments $a,b\in G$, with nonzero differences at some configuration. The inverse has the same radius. In particular $p\le 2r$, and for every integer $n$,
\[
 U_{\mathsf T}^{-n}\cA_R U_{\mathsf T}^{n}\subseteq\cA_{R^{(|n|p)}}.
\]
\end{theorem}

\begin{proof}
The drift maps each local algebra onto itself under conjugation, so the one-step radius is that of $K$. At a single site, translations of $Q$ and $P$, together with multiplication by characters of the two registers, generate the full matrix algebra. Indeed, finite Fourier inversion gives the diagonal point projections, and translations turn these into matrix units.

Conjugation by $U_K$ in the order $U_K^{-1}(\,\cdot\,)U_K$ fixes multiplication by $Q$ characters and fixes $P$ translations. A multiplier $\chi(P_x)$ becomes $\chi(P_x)\chi(\mathcal G_x(Q))$. This accounts for the first set of distances in~\eqref{eq:radius}. Each such distance is necessary because characters separate elements of $G$.

The conjugate of translation by $a$ in $Q_y$ acts on basis labels by
\[
 (Q,P)\longmapsto
 (Q+\iota_y a,\ P-\Delta_y^a\mathcal G(Q)).
\]
Apart from $Q_y$, it changes only registers $P_x$ for which $\Delta_y^a\mathcal G_x$ is nonzero. A translation amount at $x$ can depend on $Q_z$ only when some mixed difference in~\eqref{eq:radius} is nonzero. Conversely, a nonzero mixed difference makes this operator fail to commute with translation by $b$ in $Q_z$ on a suitable basis vector. Thus $z$ belongs to its support. The generators at the sites of $R$ generate $\cA_R$, so the two bounds prove~\eqref{eq:radius}. The inverse kick replaces $\mathcal G$ by $-\mathcal G$, and the inverse drift is onsite. The two inputs of a mixed difference lie within distance $r$ of the same output, so $p\le 2r$. Iterating the inclusions proves the last assertion.
\end{proof}

\begin{corollary}[Edge decomposition]\label{thm:pairwisecone}
Suppose the classical range of the kick is at most one. If
\begin{equation}\label{eq:edge}
 \mathcal G_x(Q)=g_x(Q_x)+\sum_{y\sim x}g_{xy}(Q_x,Q_y),
\end{equation}
then $p\le1$. On a graph without triangles this condition is also necessary for $p\le1$.
\end{corollary}
\begin{proof}
Each summand involves sites at distance at most one, so~\eqref{eq:radius} gives the bound. Conversely, distinct neighbors of $x$ on a graph without triangles have distance two. When $p\le1$, all mixed differences between them vanish. Fix $Q_x$ and start with all neighbors zero. The change from setting $Q_y$ to its prescribed value is independent of the other neighbors, since varying them one at a time leaves that change fixed. Summing the changes gives~\eqref{eq:edge}.
\end{proof}

In particular, for a force of the form~\eqref{eq:edge}, $A\in\cA_R$ and $B\in\cA_S$ satisfy $[U_{\mathsf T}^{-n}AU_{\mathsf T}^{n},B]=0$ whenever $d(R,S)>|n|$. The bound holds for every configuration, including those that cross a modular boundary.

The one-step radius can be twice the classical radius. The composition bound of Arrighi, Nesme and Werner~\cite[Corollary~2]{ArrighiNesmeWerner2017} limits this excess over many steps. For the memory equation it admits a direct proof.

\begin{proposition}[Propagation over several steps]\label{prop:many}
Let $r_0=\min(r,p)$. For $n\ne0$, one has
\[
 U_{\mathsf T}^{-n}\cA_R U_{\mathsf T}^{n}
 \subseteq \cA_{R^{(s_n)}},\qquad
 s_n=p+(|n|-1)r_0.
\]
\end{proposition}
\begin{proof}
It suffices to treat $n>0$, since the reversing involution in~\eqref{eq:structuralreversal} is onsite. By~\eqref{eq:radius} every first difference at distance greater than $r_0$ vanishes, so $r_0$ is a classical radius. Use the memory coordinates $(q^0,q^{-1})$ and consider a matrix unit at $y$. At time $n$ this operator tests the pair $(q_y^n,q_y^{n-1})$ and replaces it by a prescribed pair if the test succeeds. The test and the changes at $y$ depend only on the initial data within distance $nr_0\le s_n$ of $y$.

For a successful test, let $e^k$ denote the difference between the modified and original fields when both are evolved backwards. Initially $e^n,e^{n-1}$ are supported at $y$. For $k=n,\ldots,1$ the memory equation gives
\[
 e^{k-2}=2e^{k-1}-e^k+
 \mathcal G(q^{k-1}+e^{k-1})-\mathcal G(q^{k-1}).
\]
If $e^{k-1}$ and $e^k$ are supported within distance $(n-k)r_0$ of $y$, the classical radius bound confines $e^{k-2}$ to distance $(n-k+1)r_0$. The support bound follows by backward induction. To evaluate the force difference, add the known increments $e_z^{k-1}$ one site at a time. Each term in this telescoping sum is a first difference at $z$. By~\eqref{eq:radius} it depends on $q^{k-1}$ only within distance $p$ of $z$, since changes farther away give zero mixed differences. Computing those field values from the initial pair costs another $(k-1)r_0$ in radius. The total is at most
\[
 (n-k)r_0+p+(k-1)r_0=s_n .
\]
Hence both the test and the changes to the initial pair are determined within distance $s_n$ of $y$. All outside registers remain unchanged. This proves the inclusion for each single-site matrix unit and therefore for the algebra they generate.
\end{proof}

\section{Integer lifts and rounded wave dynamics}
\label{sec:quantized-model}

\subsection{Representatives and force rounding}

Let $J\ge3$, $h=\ell/J$, and $\tau=\nu h$, where $0<\nu<1$. Spatial indices belong to $\Z/J\Z$. Let $N\ge3$ be odd and write
\begin{equation*}
 I_N=\{-(N-1)/2,\ldots,(N-1)/2\}.
\end{equation*}
The map $\operatorname{cen}_N:\Z_N\to I_N$ selects the unique centered representative. All differences inside a rounded force are ordinary integer differences of these representatives. This convention defines the force on every configuration, including configurations at the modular boundary.

The odd nearest-integer map is
\begin{equation}
 \round(z)=\begin{cases}
       \lfloor z+1/2\rfloor,&z\ge0,\\
       -\lfloor-z+1/2\rfloor,&z<0.
             \end{cases}
 \qquad
 \abs{\round(z)-z}\le\frac12.
 \label{eq:rounding}
\end{equation}
Thus ties are rounded away from zero and $\round(-z)=-\round(z)$. For rational inputs, rounding can be performed by signed integer division without floating-point comparisons.

At each site store $Q_j,P_j\in(\Z_N)^s$. For a field resolution $\delta>0$, define the integer force, component by component, by
\begin{equation}
 \begin{split}
 G_j^a(Q)={}&
 \round\!\left(\nu^2(\bar Q_{j+1}^a-\bar Q_j^a)\right)
 +\round\!\left(\nu^2(\bar Q_{j-1}^a-\bar Q_j^a)\right)\\
 &-\round\!\left(\frac{\tau^2}{\delta}
               f_a(\delta\bar Q_j)\right),
 \qquad \bar Q_j=\operatorname{cen}_N Q_j.
 \end{split}
 \label{eq:rounded-force}
\end{equation}
The finite-state update is
\begin{equation}
 P_j'=P_j+G_j(Q)\pmod N,
 \qquad Q_j'=Q_j+P_j'\pmod N.
 \label{eq:new-update}
\end{equation}
For polynomial $f$ with rational coefficients and rational $h,\tau,\delta$, the entire update can be evaluated with integer arithmetic. Its inverse recovers $Q=Q'-P'$ and then subtracts the force evaluated at the recovered fields. Each site has $N^{2s}$ states.

The two edge terms in~\eqref{eq:rounded-force} have opposite signs at opposite ends of each edge. Thus the spatial kick sums to zero even after rounding. By Corollary~\ref{thm:pairwisecone} the one-step operator radius is at most one. It equals one precisely when $\nu^2(N-1)\ge1/2$. Below this threshold every rounded edge vanishes. At or above it, fix the center at the lower endpoint of $I_N$ and increase one neighbor from that value until its edge term first reaches one. This change survives reduction modulo $N$.

\begin{example}[Rounding the sum of two edges]\label{ex:joint}
On a ring with $J\ge4$ and $\nu=1/2$, replace the spatial kick for a scalar field by
\[
 \round\bigl((\bar Q_{j-1}+\bar Q_{j+1}-2\bar Q_j)/4\bigr).
\]
At the zero configuration, increasing each neighbor by one gives a mixed difference $\round(1/2)-2\round(1/4)+\round(0)=1$. The neighbors have distance two. By Theorem~\ref{thm:radius} this rule has operator radius two, although its classical radius is one. By Proposition~\ref{prop:many}, after $n\ge1$ steps the joint rule has radius at most $n+1$, and separate rounding gives a radius of at most $n$.
\end{example}

For separate rounding the support bound in physical units is $h/\tau=1/\nu$. This upper bound on propagation for arbitrary operators exceeds the characteristic speed one of~\eqref{eq:intro-pde}.

\subsection{The physical integer recurrence}

For integer fields let $G_j$ denote~\eqref{eq:rounded-force} with $\bar Q=Q$. Given $Q^{-1},Q^0$, define the unrestricted recurrence by
\[
 Q_j^{n+1}=2Q_j^n-Q_j^{n-1}+G_j(Q^n),\qquad n\ge0.
\]
Write
\begin{equation*}
 P^n=Q^n-Q^{n-1},\qquad W^n=\delta Q^n.
\end{equation*}
As long as each component of $Q^n,P^n$ lies in $I_N$, reduction modulo $N$ intertwines this recurrence with \eqref{eq:new-update}.

\begin{lemma}[Quantization residual]
\label{lem:quantization-residual}
The unrestricted physical lift satisfies
\begin{equation}
 d_t^2W_j^n-\Delta_hW_j^n+f(W_j^n)=\rho_j^n,
 \qquad
 \abs{\rho_j^{a,n}}\le\frac{3\delta}{2\tau^2},
 \label{eq:physical-recurrence}
\end{equation}
where $d_t^2W^n=(W^{n+1}-2W^n+W^{n-1})/\tau^2$ and
$\Delta_hW_j=(W_{j+1}-2W_j+W_{j-1})/h^2$. Consequently,
\begin{equation*}
 \norm{\rho^n}_h\le\frac{3\sqrt{s\ell}}{2}\frac{\delta}{\tau^2},
 \qquad \norm{z}_h^2=h\sum_j\abs{z_j}^2.
\end{equation*}
\end{lemma}
\begin{proof}
Each rounded summand differs from its argument by at most $1/2$. Multiplication by $\delta$ and division by $\tau^2$ give the componentwise bound. The identity $\nu^2/\tau^2=h^{-2}$ identifies the spatial term. Summing over $J$ sites and $s$ components proves the norm estimate. Joint rounding as in Example~\ref{ex:joint} gives the same bound with $3/2$ replaced by $1$.
\end{proof}

All stored registers agree with their centered representatives precisely when
\begin{equation}
 \max_{n,j,a}\bigl\{\abs{Q_j^{a,n}},\abs{P_j^{a,n}}\bigr\}<\frac N2.
 \label{eq:nowrap-new}
\end{equation}
Here the maximum ranges over the stored components at all times under consideration. Section~\ref{sec:controlled-wave-limit} gives a sufficient modulus in terms of the exact solution.

\subsection{The unrounded reference and its stability}

For a linear force $f(w)=\mu^2w$, the unrounded physical recurrence has the normal-mode relation
\begin{equation}
 \frac{4}{\tau^2}\sin^2\frac{\omega\tau}{2}
 =\mu^2+\frac{4}{h^2}\sin^2\frac{kh}{2}.
 \label{eq:stable-reference-dispersion}
\end{equation}
For a symmetric positive semidefinite mass matrix, replace $\mu^2$ by each of its eigenvalues and denote the largest by $\mu_{\max}^2$. All modes with positive squared frequency are in the oscillatory range if
\begin{equation}
 4\nu^2+\tau^2\mu_{\max}^2<4.
 \label{eq:full-band-cfl}
\end{equation}
The zero mode of the massless equation evolves affinely in time. For a mode of wave number $k$, let $\zeta=\tau^2(\mu^2+4h^{-2}\sin^2(kh/2))$. At the endpoints of the dimensionless stability interval $0\le\zeta\le4$, the recurrence $q_{n+1}-(2-\zeta)q_n+q_{n-1}=0$ has repeated roots and admits solutions with linear growth in $n$. The strict inequality in~\eqref{eq:full-band-cfl} excludes the upper endpoint.

Choose the principal frequency $0\leq\omega\tau<\pi$. For fixed physical $k,\mu$ and $\tau=\nu h$, expansion of \eqref{eq:stable-reference-dispersion} gives
\begin{equation}
 \omega^2=\mu^2+k^2+
 \frac{\tau^2}{12}(\mu^2+k^2)^2-
 \frac{h^2}{12}k^4+O(h^4).
 \label{eq:reference-expansion}
\end{equation}
Each limiting equation has unit characteristic speed, although the group velocities of massive modes depend on $k$. The rounding residual in Lemma~\ref{lem:quantization-residual} measures the difference between this reference recurrence and the integer update. The next section controls its accumulated effect over a fixed physical time interval.

\section{Controlled approximation of semilinear waves}
\label{sec:controlled-wave-limit}

The approximation depends on the spatial spacing $h$, the time step $\tau$, and the field spacing $\delta$. The modulus $N$ determines the available field range. We first estimate the error of the unrestricted integer recurrence and then choose $N$ large enough to prevent modular wrapping.

\subsection{A discrete energy estimate}
\label{subsec:discrete-wave-energy}

Write $(D_hz)_j=(z_{j+1}-z_j)/h$. We use
\begin{equation*}
 \langle z,w\rangle_h=h\sum_j z_j\cdot w_j,\qquad
 \|z\|_h^2=\langle z,z\rangle_h,\qquad
 \|z\|_{1,h}^2=\|z\|_h^2+\|D_hz\|_h^2.
\end{equation*}
Summation by parts gives
$\langle-\Delta_hz,w\rangle_h=\langle D_hz,D_hw\rangle_h$.
Let
\begin{equation*}
 A_h=I-\Delta_h,\qquad
 \kappa_h=1-\frac{\tau^2}{4}\left(1+\frac4{h^2}\right).
\end{equation*}
We impose the strict condition
\begin{equation}
 \kappa_h\geq\kappa_0>0.
 \label{eq:strict-energy-cfl}
\end{equation}
For fixed $\nu<1$, one may take $\kappa_0=(1-\nu^2)/2$ on all sufficiently fine grids.

\begin{lemma}[Uniform forced-wave estimate]
\label{lem:uniform-wave-energy}
Suppose
\begin{equation*}
 \frac{e^{n+1}-2e^n+e^{n-1}}{\tau^2}+A_he^n=g^n.
\end{equation*}
For
\begin{equation*}
 v^{n+1/2}=\frac{e^{n+1}-e^n}{\tau},
 \qquad
 E^{n+1/2}
 =
 \frac12\|v^{n+1/2}\|_h^2
 +\frac12\langle A_he^{n+1},e^n\rangle_h,
\end{equation*}
condition \eqref{eq:strict-energy-cfl} implies
\begin{equation}
 \begin{split}
 E^{n+1/2}
 ={}&
 \frac12\left\langle
 \left(I-\frac{\tau^2}{4}A_h\right)v^{n+1/2},
 v^{n+1/2}\right\rangle_h\\
 &+\frac12\left\|
 A_h^{1/2}\frac{e^{n+1}+e^n}{2}\right\|_h^2,
 \end{split}
 \label{eq:positive-modified-energy}
\end{equation}
\begin{equation}
 \|v^{n+1/2}\|_h+\|e^n\|_{1,h}+\|e^{n+1}\|_{1,h}
 \leq C_{\kappa_0}\sqrt{E^{n+1/2}},
 \label{eq:energy-endpoint-control}
\end{equation}
\begin{equation}
 \left|\sqrt{E^{n+1/2}}-\sqrt{E^{n-1/2}}\right|
 \leq \frac{\tau}{\sqrt{2\kappa_0}}\|g^n\|_h.
 \label{eq:sqrt-energy-bound}
\end{equation}
The constants are independent of $h$, $\tau$, and the number of sites.
\end{lemma}

\begin{proof}
The eigenvalues of $-\Delta_h$ belong to $[0,4/h^2]$.
Writing $e^{n+1}$ and $e^n$ as their average plus or minus
$\tau v^{n+1/2}/2$ proves \eqref{eq:positive-modified-energy}.
Its first term is bounded below by $\kappa_0\|v^{n+1/2}\|_h^2/2$.
For the left endpoint,
\begin{equation*}
 \|e^n\|_{1,h}
 \leq
 \left\|A_h^{1/2}\frac{e^{n+1}+e^n}{2}\right\|_h
 +\frac{\tau}{2}\|A_h^{1/2}v^{n+1/2}\|_h.
\end{equation*}
Since $\tau^2\|A_h\|/4\leq1-\kappa_0$, this gives
\eqref{eq:energy-endpoint-control} for both endpoints.

Take the inner product of the recurrence with
$(e^{n+1}-e^{n-1})/(2\tau)$.  Symmetry of $A_h$ gives the exact identity
\begin{equation*}
 E^{n+1/2}-E^{n-1/2}
 =
 \tau\left\langle g^n,
 \frac{v^{n+1/2}+v^{n-1/2}}2\right\rangle_h.
\end{equation*}
The velocity bound yields
\begin{equation*}
 |E^{n+1/2}-E^{n-1/2}|
 \leq
 \frac{\tau}{\sqrt{2\kappa_0}}\|g^n\|_h
 \left(\sqrt{E^{n+1/2}}+\sqrt{E^{n-1/2}}\right).
\end{equation*}
Cancel the sum of the square roots.  If it vanishes, the claimed inequality
holds directly.
\end{proof}

The identity term in $A_h$ controls the spatially constant mode. In the error equation below, the corresponding $e^n$ term appears on the right-hand side, leaving the original recurrence unchanged.

\subsection{Finite-time convergence and a sufficient modulus}
\label{subsec:finite-time-convergence}

Set $\mathbb T_\ell=\mathbb R/\ell\mathbb Z$ and $x_j=jh$. Write $U_h^n=(U(x_j,n\tau))_j$, and let
$u_h^0=(U(x_j,0))_j$ and $v_h^0=(U_t(x_j,0))_j$.
One can initialize the two levels using just these samples. Set
\begin{align}
 Q^0&=\round(u_h^0/\delta),\qquad W^0=\delta Q^0,
 \nonumber\\
 Q^{-1}
 &=
 \round\!\left(
 \frac{W^0-\tau v_h^0+
 \frac{\tau^2}{2}(\Delta_hW^0-f(W^0))}{\delta}
 \right),
 \qquad P^0=Q^0-Q^{-1}.
 \label{eq:second-order-integer-initialization}
\end{align}
When the smooth initial acceleration is available, the alternative
\nopagebreak
\begin{align}
 Q^0&=\round(u_h^0/\delta),\qquad P^0=Q^0-Q^{-1},\nonumber\\*
 Q^{-1}&=\round\!\left(
 \frac{u_h^0-\tau v_h^0+\tfrac12\tau^2(U_{xx,h}^0-f(u_h^0))}{\delta}
 \right)
 \label{eq:analytic-taylor-initialization}
\end{align}
has the same order of accuracy, where $U_{xx,h}^0=(U_{xx}(x_j,0))_j$. The experiments use this formula with analytic or spectrally evaluated spatial derivatives.
Rounding $U_h^{-1}/\delta$ directly when it is available gives the same estimates. The scaled memory variable $\delta P^0/\tau$ approximates the velocity at $-\tau/2$. Even for zero velocity at time zero, the initial acceleration contributes to this staggered value.

\begin{theorem}[Convergence before modular wrap]
\label{thm:finite-alphabet-wave-convergence}
Fix $\ell>0$, $T>0$, $\tau_0>0$, $s\in\mathbb N$, and $0<\nu<1$.
Let $f:\mathbb R^s\to\mathbb R^s$ be locally Lipschitz, and let
$U\in C^4(\mathbb T_\ell\times[-\tau_0,T];\mathbb R^s)$
solve \eqref{eq:intro-pde}.
Set
\begin{equation*}
 M=\sup_{x,t}|U(x,t)|,\qquad
 \varepsilon_h=h^2+\tau^2+\frac{\delta}{\tau^2},
 \qquad \tau=\nu h.
\end{equation*}
Assume $\tau\leq\min(\tau_0,1)$ and
\eqref{eq:strict-energy-cfl}.
There are constants $C_T$ and $\varepsilon_*>0$, depending on the
stated solution, $f,\ell,s,\nu,\kappa_0,T$, but independent of
$h,\delta,N$, with the following property.
If $\varepsilon_h\leq\varepsilon_*$, initialize by
\eqref{eq:second-order-integer-initialization} or
\eqref{eq:analytic-taylor-initialization} and choose an odd integer
\begin{equation}
 N>\frac{4(M+1)}{\delta}.
 \label{eq:sufficient-modulus}
\end{equation}
Put $n_T=\lfloor T/\tau\rfloor$. Then the finite-state trajectory has
an integer lift without wrap at stored field levels $-1\leq n\leq n_T$
and memory levels $0\leq n\leq n_T$, with transitions performed for
$0\leq n<n_T$, and
\begin{equation}
 \max_{0\leq n\leq\lfloor T/\tau\rfloor}
 \left(
 \|W^n-U_h^n\|_{1,h}
 +
 \left\|\frac{\delta P^n}{\tau}
 -
 \bigl(U_t(x_j,(n-\tfrac12)\tau)\bigr)_j\right\|_h
 \right)
 \leq C_T\varepsilon_h.
 \label{eq:main-convergence-estimate}
\end{equation}
In particular, $\delta=O(h^4)$ gives second-order convergence.
\end{theorem}

\begin{proof}
\emph{Globally Lipschitz forces.}
First suppose $f$ is globally Lipschitz, with constant $L_f$.
Taylor expansion of the smooth solution gives
\begin{equation*}
 \frac{U_h^{n+1}-2U_h^n+U_h^{n-1}}{\tau^2}
 =
 \Delta_hU_h^n-f(U_h^n)+\xi^n,
 \qquad
 \|\xi^n\|_h\leq C(\tau^2+h^2).
\end{equation*}
The Taylor remainders are uniform on the stated compact spacetime interval.
Subtract this identity from \eqref{eq:physical-recurrence}.
For $e^n=W^n-U_h^n$, we obtain
\begin{equation*}
 \frac{e^{n+1}-2e^n+e^{n-1}}{\tau^2}+A_he^n
 =
 e^n-\bigl(f(W^n)-f(U_h^n)\bigr)+\rho^n-\xi^n.
\end{equation*}
The deterministic rounding residual satisfies
\begin{equation*}
 \|\rho^n\|_h\leq
 \frac{3\sqrt{s\ell}}2\,\frac{\delta}{\tau^2}.
\end{equation*}
Let $\mathcal E_n=\sqrt{E^{n-1/2}}$, with $E$ defined for this error.
The endpoint estimate in Lemma~\ref{lem:uniform-wave-energy} gives
$\|e^n\|_h\leq C_{\kappa_0}\mathcal E_n$, and hence
\begin{equation*}
 \mathcal E_{n+1}
 \leq
 (1+C_0\tau)\mathcal E_n
 +C_1\tau\left(h^2+\tau^2+\frac{\delta}{\tau^2}\right).
\end{equation*}
Here $C_0,C_1$ are independent of the grid spacing.
Discrete Gronwall yields
\begin{equation}
 \max_{0\leq n\tau\leq T}\mathcal E_n
 \leq
 \exp(C_0(T+\tau))
 \left(\mathcal E_0+
 C_1(T+\tau)\left(h^2+\tau^2+\frac{\delta}{\tau^2}\right)\right).
 \label{eq:gronwall-energy}
\end{equation}

\emph{Initialization.}
Componentwise rounding gives
$\|e^0\|_{1,h}\leq C\delta(1+h^{-1})$.
Let $e^{-1}=W^{-1}-U_h^{-1}$.
Comparing \eqref{eq:second-order-integer-initialization} with the backward
Taylor expansion of $U$ gives
\begin{equation*}
 \left\|\frac{e^0-e^{-1}}{\tau}\right\|_h
 \leq
 C\left(
 \tau^2+\tau h^2+\frac{\delta}{\tau}
 +\frac{\tau\delta}{h^2}+\tau\delta
 \right).
\end{equation*}
The term $\tau\delta/h^2$ comes from applying $\Delta_h$ to the
rounded initial field.  Since $\tau=\nu h$, it is bounded by a constant
times $\delta/\tau$.
For \eqref{eq:analytic-taylor-initialization}, direct Taylor expansion
instead gives $C(\tau^2+\delta/\tau)$ for the same velocity error,
while the initial field estimate is unchanged.
The positive-energy identity and
$\tau\|A_h^{1/2}\|\leq2$ imply
\begin{equation*}
 \mathcal E_0
 \leq
 C\left(
 \|e^0\|_{1,h}
 +\left\|\frac{e^0-e^{-1}}{\tau}\right\|_h
 \right)
 \leq C\left(h^2+\tau^2+\frac{\delta}{\tau^2}\right).
\end{equation*}
Insert this into \eqref{eq:gronwall-energy} and use the endpoint estimate.
The backward difference of the exact solution differs from
$U_t(\,\cdot\,,(n-\tfrac12)\tau)$ by $O(\tau^2)$.
This proves \eqref{eq:main-convergence-estimate} for the unrestricted
integer lift with globally Lipschitz $f$.

\emph{Locally Lipschitz forces.}
Let $f_*=f\circ\Pi$, where $\Pi$ is the nearest-point projection onto the closed ball of radius $M+2$ about zero. The projection is nonexpansive and $f$ is Lipschitz on this compact ball, so $f_*$ is globally Lipschitz.
The exact solution also solves the equation with $f_*$.
The preceding argument applies to the quantized update using $f_*$.
In one spatial dimension there is a constant $C_\ell$, independent of
the grid, such that
\begin{equation*}
 \max_j|z_j|\leq C_\ell\|z\|_{1,h}.
\end{equation*}
Indeed, the discrete mean $\bar z=J^{-1}\sum_jz_j$ satisfies $|\bar z|\leq\ell^{-1/2}\|z\|_h$. Summing nearest-neighbor differences along a path gives $|z_j-z_k|\leq\ell^{1/2}\|D_hz\|_h$. Averaging this inequality over $k$ yields
\begin{equation*}
 \max_j|z_j|\leq\ell^{-1/2}\|z\|_h+\ell^{1/2}\|D_hz\|_h.
\end{equation*}
Thus
\begin{equation*}
 \max_{0\leq n\leq n_T,j}|W_j^n-U(x_j,n\tau)|
 \leq C_\ell C_T\varepsilon_h.
\end{equation*}
The endpoint bound~\eqref{eq:energy-endpoint-control} at $n=-1$ gives the same estimate for $W^{-1}$. Choose $\varepsilon_*$ so that both upper bounds are at most $1/2$.
The truncated trajectory stays in $\{|z|\leq M+1\}$.
Consequently $f_*(W_j^n)=f(W_j^n)$ at every update.
The sampled field $u_h^0$ and its rounded value $W^0$ lie in the same ball, so the prescribed initializations coincide for $f$ and $f_*$. The truncated and original integer trajectories agree by induction.
This transfers the error estimate to the original nonlinear force.

\emph{Finite modulus.}
The preceding bounds give
\begin{equation*}
 |Q_j^{a,n}|\leq\frac{M+1}{\delta},
 \qquad
 |P_j^{a,n}|
 =
 |Q_j^{a,n}-Q_j^{a,n-1}|
 \leq\frac{2(M+1)}{\delta}.
\end{equation*}
Condition \eqref{eq:sufficient-modulus} places every integer field and
memory register strictly between $-N/2$ and $N/2$, hence within its
centered representative interval.
The reductions modulo $N$ of the integer states satisfy
\eqref{eq:new-update}.  At every step the centered field
representatives equal the integer fields, so the finite-state update
evaluates the same force.  Induction proves agreement of the modular and integer trajectories through the stated final time.
\end{proof}

\begin{corollary}[An energy-based register range]
\label{cor:energy-register-range}
In Theorem~\ref{thm:finite-alphabet-wave-convergence}, suppose in addition that $f=\nabla V$ with $V\geq0$.
Let
\begin{equation*}
 \mathcal H_0
 =
 \int_{\mathbb T_\ell}
 \left(
 \frac12|U_t(x,0)|^2+
 \frac12|U_x(x,0)|^2+V(U(x,0))
 \right)\,dx.
\end{equation*}
Then the constant $M$ in \eqref{eq:sufficient-modulus} can be replaced by
\begin{equation*}
 M_T^{\mathrm{en}}
 =
 \ell^{-1/2}
 \left(\|U(\,\cdot\,,0)\|_{L^2}
 +(T+\tau_0)\sqrt{2\mathcal H_0}\right)
 +\ell^{1/2}\sqrt{2\mathcal H_0}.
\end{equation*}
\end{corollary}

\begin{proof}
Multiplication of \eqref{eq:intro-pde} by $U_t$ and
periodic integration by parts show that $\mathcal H(t)=\mathcal H_0$.
Thus
\begin{equation*}
 \|U_x(t)\|_{L^2}\leq\sqrt{2\mathcal H_0},
 \quad
 \|U_t(t)\|_{L^2}\leq\sqrt{2\mathcal H_0},
 \quad
 \|U(t)\|_{L^2}
 \leq\|U(0)\|_{L^2}+|t|\sqrt{2\mathcal H_0}.
\end{equation*}
For a periodic vector-valued function,
$\|z\|_\infty\leq\ell^{-1/2}\|z\|_{L^2}
+\ell^{1/2}\|z_x\|_{L^2}$.
Combining the estimates proves the claim.
\end{proof}

\subsection{Sharp precision and the size of the registers}

Each rounded force term contributes an integer multiple of $\delta/\tau^2$ to one acceleration component. Each centered field component has absolute value at most $\delta(N-1)/2$. We first determine the spacing needed for accuracy over all smooth solutions.

\begin{theorem}[Sharp field spacing]\label{thm:sharp}
Fix $\ell,T,\tau_0>0$, $s\ge1$ and $0<\nu<1$. Along any sequence $h=\ell/J\to0$ with $\tau=\nu h$, consider the unrestricted recurrence with either Taylor initialization of Theorem~\ref{thm:finite-alphabet-wave-convergence}. Take the same $\delta(h)>0$ for all locally Lipschitz forces and all $C^4$ solutions of~\eqref{eq:intro-pde} on $[-\tau_0,T]$. The error on the left of~\eqref{eq:intro-bound} tends to zero for every such problem if and only if $\delta=o(h^2)$. The assertion that this error is $O(h^2)$ for every such problem is equivalent to $\delta=O(h^4)$. The error constants may depend on the problem.
\end{theorem}

\begin{proof}
The upper bounds follow from Theorem~\ref{thm:finite-alphabet-wave-convergence}. For necessity, put $\sigma=\delta/\tau^2$ and take the constant force $f=(c,0,\ldots,0)$ with $c\in[0,1]$ and zero Cauchy data. Only the first component can be nonzero. Its exact value $U_1(t)$ is $-ct^2/2$, and its register $Q^n$ is the same at every site. Both initializations give
\[
 Q^n=n\round(c/(2\sigma))-\frac{n(n+1)}2\round(c/\sigma).
\]
If $\sigma\ge b>0$ along a subsequence, choose a single $0<c<\min(1,b/2)$. Both rounded values vanish there, so convergence fails at $n=n_T$.

For second-order accuracy we now have $\sigma\to0$. Write $r(x)=\round(x)-x$ and $t=t_{n_T}$. Then
\[
 \delta Q^{n_T}-U_1(t)
 =\sigma\left[-\frac{t^2}{2}r(c/\sigma)
       +t\tau\left(r(c/(2\sigma))-\tfrac12 r(c/\sigma)\right)\right].
\]
If $\sigma/h^2$ were unbounded, pass to a subsequence on which it tends to infinity. The left side is $O_c(h^2)$ for each fixed $c$ because the spatial error is constant. Dividing by $\sigma$ and using $t\to T>0$ gives $r(c/\sigma)\to0$ for each $c$. Bounded convergence would imply that $\int_0^1|r(c/\sigma)|\,dc$ tends to zero. Yet $|r(x)|$ is the distance to $\Z$, a periodic function of mean $1/4$. Splitting $[0,1/\sigma]$ into unit intervals shows that the integral tends to $1/4$. This contradiction proves $\sigma=O(h^2)$.
\end{proof}

The same conclusions apply to centered representatives whenever the moduli accommodate the integer trajectories. A particular solution can require much less precision. For example, the zero solution of an equation with $f(0)=0$ is represented exactly at every spacing.

\begin{proposition}[Register sizes]\label{prop:registers}
Suppose $\delta=O(h^4)$ under the assumptions of Theorem~\ref{thm:finite-alphabet-wave-convergence}. For the unrestricted integer trajectory let $N_Q,N_P$ be the smallest odd integers at least three that contain, in their respective centered intervals, every component of $Q^{-1},\ldots,Q^{n_T}$ and of $P^0,\ldots,P^{n_T}$. Then
\begin{equation}\label{eq:register-limits}
 \delta N_Q\longrightarrow 2\max_{x,t,a}|U_a(x,t)|,\qquad
 \frac{\delta}{\tau}N_P\longrightarrow 2\max_{x,t,a}|\partial_tU_a(x,t)|,
\end{equation}
where $0\le t\le T$. The two moduli can be used together in a reversible rule with the same one-cell bound.
\end{proposition}

\begin{proof}
The error bounds at the stored field levels, including $-1$, and the discrete Sobolev inequality give uniform pointwise error $O(h^2)$. For increments use $\max_j|z_j|\le h^{-1/2}\|z\|_h$ in~\eqref{eq:main-convergence-estimate}. The scaled increments thus approximate the staggered velocities with pointwise error $O(h^{3/2})$. The sample grids become dense and their negative times approach zero. Continuity gives convergence of both sampled maxima. For a largest absolute integer entry $m$, the smallest allowed modulus is $\max(3,2m+1)$, proving~\eqref{eq:register-limits}.

For distinct moduli evaluate the force on centered $Q$ representatives, add it to $P$ modulo $N_P$, and use
\[
 Q'=Q+\operatorname{cen}_{N_P}(P')\pmod{N_Q}.
\]
Each shear is invertible. The drift is onsite, and the kick proof of Theorem~\ref{thm:radius} uses characters of the increment group and translations of the field group separately. It therefore gives the same support bound. Write $R(Q,P)=(Q,-P)$. Then $RKR=K^{-1}$ and, by oddness of the centered representative, $RDR=D^{-1}$. Thus $DR$ is an involution and $(DR)(DK)(DR)=K^{-1}D^{-1}$. Induction gives the prescribed integer trajectory because each stored value lies in its centered interval.
\end{proof}

For $\delta$ proportional to $h^4$ and positive maxima in~\eqref{eq:register-limits}, the two moduli have orders $h^{-4}$ and $h^{-3}$. Their joint alphabet needs $7s\log_2(1/h)+O(1)$ bits per site. A common modulus needs $8s\log_2(1/h)+O(1)$ bits. These counts refer to the two register representations of the given trajectory.

\subsection{An exact nonlinear traveling wave}
\label{subsec:exact-cn-wave}

\begin{proposition}[Quartic traveling waves]
\label{prop:quartic-cn-wave}
Let $\alpha>0$, $A>0$, and let $K(m)$ denote the complete elliptic
integral of the first kind with parameter $m$. Write $\operatorname{cn}$, $\operatorname{sn}$, and $\operatorname{dn}$ for the Jacobi elliptic functions in the same parameter convention.
Set
\begin{equation*}
 \kappa=\frac{4K(1/2)}{\ell},\qquad
 \Omega=\sqrt{\kappa^2+\alpha A^2}.
\end{equation*}
Then
\begin{equation}
 u(x,t)=A\,\operatorname{cn}\left(\kappa x-\Omega t\,\middle|\,\frac12\right)
 \label{eq:quartic-cn-wave}
\end{equation}
is a smooth $\ell$-periodic solution of
\begin{equation*}
 u_{tt}-u_{xx}+\alpha u^3=0.
\end{equation*}
Its initial velocity is
\begin{equation*}
 u_t(x,0)=A\Omega\,
 \operatorname{sn}\left(\kappa x\,\middle|\,\frac12\right)
 \operatorname{dn}\left(\kappa x\,\middle|\,\frac12\right).
\end{equation*}
\end{proposition}

\begin{proof}
In parameter notation, the Jacobi identity is
\begin{equation*}
 \frac{d^2}{dz^2}\operatorname{cn}(z|m)
 =
 (2m-1)\operatorname{cn}(z|m)
 -2m\operatorname{cn}(z|m)^3.
\end{equation*}
At $m=1/2$ it reduces to $\operatorname{cn}''=-\operatorname{cn}^3$.
Substitution of \eqref{eq:quartic-cn-wave} therefore gives
\begin{equation*}
 u_{tt}-u_{xx}+\alpha u^3
 =
 A\bigl(-\Omega^2+\kappa^2+\alpha A^2\bigr)
 \operatorname{cn}\left(\kappa x-\Omega t\,\middle|\,\tfrac12\right)^3
 =0.
\end{equation*}
The real period is $4K(1/2)$.
Finally, $\operatorname{cn}'=-\operatorname{sn}\operatorname{dn}$
gives the stated initial velocity.
\end{proof}

On the covering space, \eqref{eq:quartic-cn-wave} is the Lorentz transform
of the homogeneous quartic oscillator
$A\operatorname{cn}(A\sqrt{\alpha}\,t|1/2)$, with boost speed
$v=\kappa/\Omega<1$.
Its phase velocity $\Omega/\kappa$ exceeds one, whereas disturbances propagate along the characteristics of the wave operator.
Theorem~\ref{thm:finite-alphabet-wave-convergence} gives a convergence test
against this exact solution, with the nonlinear force evaluated at every time step.
The elliptic identities and periods used here are tabulated in the NIST
Digital Library of Mathematical Functions, equation 22.13.14 and Tables 22.13.1 and 22.4.1
\cite{NISTDLMF}. We use the parameter convention $m=k^2$.

\section{Coupled scalar fields and symmetry breaking}
\label{sec:coupled}

\subsection{The common characteristic speed}

For two scalar fields $(\phi,\chi)$ take $f=\nabla V$, where
\begin{equation}
 \begin{split}
 V(\phi,\chi)={}&\frac{m_\phi^2}{2}\phi^2+
 \frac{m_\chi^2}{2}\chi^2+
 \frac{\eta}{2}(\phi-\chi)^2\\
 &+\frac{\lambda_\phi}{4}\phi^4+
 \frac{\lambda_\chi}{4}\chi^4+
 \frac g2\phi^2\chi^2.
 \end{split}
 \label{eq:coupled-potential}
\end{equation}
The forces are
\begin{align}
 f_\phi&=m_\phi^2\phi+\eta(\phi-\chi)
                    +\lambda_\phi\phi^3+g\phi\chi^2,\\
 f_\chi&=m_\chi^2\chi-\eta(\phi-\chi)
                    +\lambda_\chi\chi^3+g\chi\phi^2.
 \label{eq:coupled-forces}
\end{align}
Nonnegative mass squares, $\eta\ge0$, $\lambda_\phi,\lambda_\chi\ge0$, and $g\ge0$ make $V$ nonnegative. For the continuum field $U=(\phi,\chi)$, the energy
\begin{equation}
 H[U]=\int_0^\ell\left[
       \tfrac12\abs{\partial_tU}^2+
       \tfrac12\abs{\partial_xU}^2+V(U)\right]\dd x
 \label{eq:continuum-energy}
\end{equation}
is conserved along smooth periodic solutions. Section~\ref{sec:numerics} evaluates its discrete analogue along rounded trajectories.

On a bounded domain $D$ in the covering spacetime the action is
\begin{equation}
 S_D=\int_D\dd t\,\dd x\,
 \left[\tfrac12\partial_\mu\phi\,\partial^\mu\phi+
       \tfrac12\partial_\mu\chi\,\partial^\mu\chi-V(\phi,\chi)\right],
 \label{eq:lorentz-action}
\end{equation}
with Minkowski metric $\diag(1,-1)$. Both fields transform as scalars. The identity coefficient of the spatial Laplacian gives both fields the same characteristic speed. Lorentz boosts act on solutions on the covering spacetime wherever the transformed solution is defined. In general they do not preserve the spatial identification $x\sim x+\ell$.

\begin{lemma}[Uniform smoothness]\label{lem:smooth}
For fixed smooth periodic Cauchy data, nonnegative mass squares and nonnegative $\eta,\lambda_\phi,\lambda_\chi,g$, the continuum solution exists smoothly for all time. On each compact time interval its $C^k$ norms, for each fixed $k$, are bounded uniformly as the coefficients vary in a compact subset of this range.
\end{lemma}
\begin{proof}
Write $L=\sqrt{-\partial_x^2}$ on the circle. For $|t|\le A$, the free propagators $\cos(tL)$ and $\sin(tL)/L$ map $H^m$ boundedly into $H^m$ and $H^{m+1}$, respectively, with the zero Fourier mode of the latter assigned the multiplier $t$. These bounds follow from their Fourier multipliers. In the integral equation
\[
 U(t)=\cos(tL)U(0)+\frac{\sin(tL)}L U_t(0)
 -\int_0^t\frac{\sin((t-r)L)}L f(U(r))\,dr,
\]
the force is locally Lipschitz from $H^1$ to $L^2$ by the one-dimensional Sobolev embedding. On a closed ball in $C([-a,a];H^1)$ containing the free solution in its interior, the integral term has norm and Lipschitz constant bounded by $C a$ for $a\le1$. Contraction gives a unique local solution with continuous $L^2$ velocity. The lifespan is uniform on bounded sets of initial data in $H^1\times L^2$.

The same argument applies at every higher integer regularity since $H^m$ is an algebra for $m\ge1$. More precisely, a bound for $U$ in $H^m$ bounds $f(U)$ there, and the integral formula and its time derivative then bound $(U,U_t)$ in $H^{m+1}\times H^m$ for smooth data. Thus the local solution is smooth. Conservation of~\eqref{eq:continuum-energy} bounds both first derivatives in $L^2$, and $\|U(t)\|_{L^2}\le\|U(0)\|_{L^2}+|t|\sqrt{2H[U]}$. This permits continuation on every finite interval. Induction in $m$, followed by the equation for higher time derivatives and Sobolev embedding, gives the claimed uniform bounds.
\end{proof}

\subsection{The symmetric invariant manifold}

When the two bare masses and the two quartic self-couplings agree, species exchange commutes with both the rounded and the continuum dynamics. A common mass square $m^2$ contributes $m^2(u^2+v^2)/2$ in the coordinates below. We specialize to $m^2=0$ to isolate the mass generated by the quadratic coupling.

Set $m_\phi^2=m_\chi^2=0$ and $\lambda_\phi=\lambda_\chi=\lambda$, and use
\begin{equation*}
 u=(\phi+\chi)/\sqrt2,\qquad
 v=(\phi-\chi)/\sqrt2
\end{equation*}
as real coordinates on the lifted fields. The potential is
\begin{equation}
 V(u,v)=\eta v^2+
       \frac{\lambda+g}{8}(u^4+v^4)+
       \frac{3\lambda-g}{4}u^2v^2.
 \label{eq:symmetric-uv-potential}
\end{equation}

\begin{proposition}[Symmetric reduction]
\label{prop:symmetric-reduction}
For equal field and memory registers of the two species at the initial step, the rounded automaton preserves those equalities at every step, for every odd modulus. With equal initial integer representatives, the lifted recurrence has $v=0$. A smooth continuum solution with $v(0)=v_t(0)=0$ also has $v=0$, and its symmetric field satisfies
\begin{equation}
 u_{tt}-u_{xx}+\frac{\lambda+g}{2}u^3=0.
 \label{eq:reduced-quartic-wave}
\end{equation}
The zero-background continuum linearization has $\omega_u^2=k^2$ and $\omega_v^2=k^2+2\eta$.
\end{proposition}
\begin{proof}
The force is equivariant under exchange of the two species. Equal registers therefore receive equal integer kicks and drifts. The same exchange maps $v$ to $-v$ in the continuum equation. Smooth solutions with the same Cauchy data are unique by a wave energy estimate, since the polynomial force is Lipschitz on bounded sets. Exchange-symmetric initial data therefore give $v=0$. Differentiating \eqref{eq:symmetric-uv-potential} at $v=0$ gives \eqref{eq:reduced-quartic-wave}. The two Hessian eigenvalues at the origin are $0$ and $2\eta$.
\end{proof}

\subsection{Antisymmetric response to unequal quartic couplings}

Keep zero bare masses and set
\begin{equation*}
 \lambda_\phi=\lambda+\varepsilon,\qquad
 \lambda_\chi=\lambda-\varepsilon,
 \qquad \abs{\varepsilon}<\lambda.
\end{equation*}
The potential acquires
\begin{equation*}
 V_\varepsilon-V_0=
       \frac\varepsilon2(u^3v+uv^3).
\end{equation*}
The exact continuum equations become
\begin{align}
 u_{tt}-u_{xx}
 &+\frac{\lambda+g}{2}u^3+
   \frac{3\lambda-g}{2}uv^2+
   \frac\varepsilon2(3u^2v+v^3)=0,\label{eq:asym-u}\\
 v_{tt}-v_{xx}+2\eta v
 &+\frac{\lambda+g}{2}v^3+
   \frac{3\lambda-g}{2}u^2v+
   \frac\varepsilon2(u^3+3uv^2)=0.\label{eq:asym-v}
\end{align}
If $v(0)=v_t(0)=0$, then $v_{tt}(0)=-\varepsilon u(0)^3/2$.

For a time-dependent periodic field, write
\begin{equation*}
 \|w\|_{X_T}
 =\sup_{0\leq t\leq T}
 \left(\|w(t)\|_{H^1(\mathbb T_\ell)}
       +\|w_t(t)\|_{L^2(\mathbb T_\ell)}\right).
\end{equation*}

\begin{proposition}[First variation in the quartic coupling]
\label{prop:first-variation}
Fix $0<\varepsilon_0<\lambda$ and smooth initial data independent of $\varepsilon$, with $v(0)=v_t(0)=0$.
Suppose the solutions $(u_\varepsilon,v_\varepsilon)$ exist smoothly on $[0,T]$ for every $|\varepsilon|\leq\varepsilon_0$ and satisfy
\begin{equation*}
 \sup_{|\varepsilon|\leq\varepsilon_0}
 \left(\|u_\varepsilon\|_{X_T}+\|v_\varepsilon\|_{X_T}\right)\leq B.
\end{equation*}
Let $u_0$ be the symmetric solution. We write $v_1$ for the coefficient of $\varepsilon$ in the expansion at zero. Define it by
\begin{equation}
 (v_1)_{tt}-(v_1)_{xx}+
 \left(2\eta+\frac{3\lambda-g}{2}u_0^2\right)v_1
 =-\frac12u_0^3,
 \qquad v_1(0)=(v_1)_t(0)=0.
 \label{eq:first-order-generated-field}
\end{equation}
Then
\begin{equation}
 \|u_\varepsilon-u_0\|_{X_T}\leq C|\varepsilon|^2,
 \qquad
 \|v_\varepsilon-\varepsilon v_1\|_{X_T}\leq C|\varepsilon|^3,
 \label{eq:continuum-first-variation-bound}
\end{equation}
where $C$ depends on $B,T,\ell,\eta,\lambda,g,\varepsilon_0$ and the common initial data, but is independent of $\varepsilon$.
\end{proposition}

\begin{proof}
For $w_{tt}-w_{xx}+a(x,t)w=F$ with bounded $a$, multiplying by $w_t$ and adding the derivative of $\|w\|_{L^2}^2/2$ gives, by Gronwall's inequality,
\begin{equation*}
 \|w\|_{X_T}\leq C
 \left(\|w(0)\|_{H^1}+\|w_t(0)\|_{L^2}
             +\int_0^T\|F(t)\|_{L^2}\,dt\right).
\end{equation*}
The same estimate holds for a bounded matrix coefficient. The embedding $H^1(\mathbb T_\ell)\subset L^\infty(\mathbb T_\ell)$ bounds all polynomial coefficients uniformly under the stated hypothesis. Apply this estimate to the difference between the equations at $\varepsilon$ and at zero. The explicit parameter-dependent force is $O(|\varepsilon|)$ in $L^2$, so
$\|u_\varepsilon-u_0\|_{X_T}+\|v_\varepsilon\|_{X_T}\leq C|\varepsilon|$.

In the $u$ equation, factor $u_\varepsilon^3-u_0^3$ into a bounded coefficient times $u_\varepsilon-u_0$. The remaining terms $u_\varepsilon v_\varepsilon^2$ and $\varepsilon(3u_\varepsilon^2v_\varepsilon+v_\varepsilon^3)/2$ are $O(|\varepsilon|^2)$ in $L^2$. The energy estimate gives the first bound in~\eqref{eq:continuum-first-variation-bound}. Next set $r=v_\varepsilon-\varepsilon v_1$ and move
$[2\eta+(3\lambda-g)u_0^2/2]r$ to the left. The remaining sources are constant multiples of
\begin{equation*}
 (u_\varepsilon^2-u_0^2)v_\varepsilon,\qquad
 v_\varepsilon^3,\qquad
 \varepsilon(u_\varepsilon^3-u_0^3),\qquad
 \varepsilon u_\varepsilon v_\varepsilon^2.
\end{equation*}
Each has $L^2$ norm at most $C|\varepsilon|^3$. The initial data for $r$ vanish, so the energy estimate proves the second bound.
\end{proof}

Species exchange and uniqueness also give $u_{-\varepsilon}=u_\varepsilon$ and $v_{-\varepsilon}=-v_\varepsilon$.
For $g,\eta\ge0$, Lemma~\ref{lem:smooth} supplies all the required bounds on any fixed time interval. There is also an amplitude bound uniform in time. Put $H_*=\sup_{|\varepsilon|\le\varepsilon_0}H[U_\varepsilon](0)$, where $U_\varepsilon=(\phi_\varepsilon,\chi_\varepsilon)$. Since $V_\varepsilon\ge(\lambda-\varepsilon_0)|U_\varepsilon|^4/8$, at each time some point has fourth power at most $8H_*/(\ell(\lambda-\varepsilon_0))$. Integrating $U_x$ from that point gives
\[
 \|U_\varepsilon(t)\|_\infty
 \le \left(\frac{8H_*}{\ell(\lambda-\varepsilon_0)}\right)^{1/4}
       +\sqrt{2\ell H_*}.
\]
This bound can be used for $M$ in~\eqref{eq:sufficient-modulus}. The error estimate still depends on the observation time.

\subsection{Resolving a small response on the integer grid}

Write $u_{h,\varepsilon}^n=(W_\phi^n+W_\chi^n)/\sqrt2$ and $v_{h,\varepsilon}^n=(W_\phi^n-W_\chi^n)/\sqrt2$. Set $d_t^-z^n=(z^n-z^{n-1})/\tau$. The antisymmetric force is
\[
 F_\varepsilon(u,v)=2\eta v+\tfrac{\lambda+g}{2}v^3
  +\tfrac{3\lambda-g}{2}u^2v+\tfrac{\varepsilon}{2}(u^3+3uv^2).
\]
On the symmetric manifold $F_0(u,0)=0$ for every $u$. Consequently an error in the symmetric field has only a small effect on the force when $|v|$ and $|\varepsilon|$ are small.

\begin{theorem}[Discrete first variation]\label{thm:discrete-response}
Under the hypotheses of Proposition~\ref{prop:first-variation}, suppose the solutions extend to $[-\tau_0,T]$ with a common $C^4$ bound. Use either Taylor initialization of Theorem~\ref{thm:finite-alphabet-wave-convergence}, its Courant and smallness conditions uniformly in $\varepsilon$, and~\eqref{eq:sufficient-modulus} with a common amplitude bound. Then
\begin{equation}\label{eq:discrete-first-variation-bound}
\begin{split}
 \max_{0\le n\le n_T}\bigl(&\|v_{h,\varepsilon}^n-\varepsilon S_h v_1(t_n)\|_{1,h}\\
 &+\|d_t^-v_{h,\varepsilon}^n-\varepsilon S_h(v_1)_t(t_n-\tau/2)\|_h\bigr)\\
 &\le C_T\left(|\varepsilon|^3+|\varepsilon|(h^2+\tau^2)+\frac{\delta}{\tau^2}\right).
\end{split}
\end{equation}
The constant is independent of $\varepsilon,h,\delta,N$.
\end{theorem}
\begin{proof}
The $C^4$ extension of $u_0$ is bounded in $H^1$ on $[-\tau_0,T]$. Since the data at zero are smooth, the regularity argument in Lemma~\ref{lem:smooth} gives smoothness on this interval. Only the $H^1$ bound is needed for this step. The same integral formula and the linear energy estimate in Proposition~\ref{prop:first-variation} extend $v_1$ smoothly to negative times down to $-\tau_0$. Abbreviate $u^n=u_{h,\varepsilon}^n$, $v^n=v_{h,\varepsilon}^n$, $b^n=S_hu_0(t_n)$ and $z^n=\varepsilon S_hv_1(t_n)$. Taylor expansion and~\eqref{eq:first-order-generated-field} give
\[
 \|d_t^2 z^n-\Delta_h z^n+F_\varepsilon(b^n,z^n)\|_h
 \le C\bigl(|\varepsilon|(h^2+\tau^2)+|\varepsilon|^3\bigr)
 \quad(0\le n<n_T).
\]
Indeed, the terms linear in $\varepsilon$ cancel in the differential equation and the remaining terms are cubic in $\varepsilon$.

Theorem~\ref{thm:finite-alphabet-wave-convergence} bounds both numerical fields uniformly in the maximum norm. Its constants are uniform here since the solutions have a common $C^4$ bound and the forces have a common Lipschitz bound on the relevant ball. Together with~\eqref{eq:continuum-first-variation-bound} and $H^1\subset L^\infty$ this gives
$\|u^n-b^n\|_h\le C(\varepsilon_h+\varepsilon^2)$.
Since $\partial_u F_\varepsilon=(3\lambda-g)uv+\tfrac32\varepsilon(u^2+v^2)$, this derivative is $O(|\varepsilon|)$ at $v=z_j^n$ throughout the bounded range of $u$. The derivative $\partial_v F_\varepsilon$ is uniformly bounded. Varying $v$ first and then $u$ gives
\[
 \|F_\varepsilon(u^n,v^n)-F_\varepsilon(b^n,z^n)\|_h
 \le C\|v^n-z^n\|_h+C|\varepsilon|(\varepsilon_h+\varepsilon^2).
\]

Put $r^n=v^n-z^n$. The two species start with identical displacements, hence $r^0=0$. In the second Taylor level the symmetric velocity and Laplacian cancel on subtraction. For both initializations we obtain pointwise
\[
 v^{-1}=-\tfrac14\varepsilon\tau^2(b^0)^3+O(\delta+|\varepsilon|\tau^2\delta),
 \qquad
 z^{-1}=-\tfrac14\varepsilon\tau^2(b^0)^3+O(|\varepsilon|\tau^3).
\]
Rounding in~\eqref{eq:second-order-integer-initialization} also affects the acceleration through $W^0$. Thus $\|d_t^-r^0\|_h\le C(\delta/\tau+|\varepsilon|\tau^2)$. Since $r^0=0$, the initial energy equals $\|d_t^-r^0\|_h^2/2$.

Project~\eqref{eq:physical-recurrence} onto the antisymmetric coordinate. Its residual has norm at most $C\delta/\tau^2$. Subtracting the equation for $z$ and adding $r^n$ on both sides gives $d_t^2r^n+A_hr^n=g^n$, where
\[
 \|g^n\|_h\le C\|r^n\|_h+
 C\left(|\varepsilon|^3+|\varepsilon|(h^2+\tau^2)+\delta/\tau^2\right).
\]
Lemma~\ref{lem:uniform-wave-energy} and the iteration in~\eqref{eq:gronwall-energy} bound $\|r^n\|_{1,h}+\|d_t^-r^n\|_h$ by the right side of~\eqref{eq:discrete-first-variation-bound}. Replacing $d_t^-z^n$ by the sampled midpoint derivative costs $O(|\varepsilon|\tau^2)$.
\end{proof}

For $0<|\varepsilon|\to0$ and $h\to0$, the scaled response $v_{h,\varepsilon}/\varepsilon$ converges to $v_1$ provided
\begin{equation}\label{eq:joint}
 \delta=o(\tau^2|\varepsilon|).
\end{equation}
In particular, this estimate allows $|\varepsilon|$ to decrease faster than $h^2$. To make the two discretization terms in~\eqref{eq:discrete-first-variation-bound} smaller than $|\varepsilon|^3$, it suffices to take $h^2+\tau^2=o(\varepsilon^2)$ and $\delta=o(\tau^2|\varepsilon|^3)$.

\begin{example}[A response lost to rounding]\label{ex:locked}
Take $\ell=1$, odd $J\to\infty$, $\tau=h/2$, $\delta=h^4/64$, $\lambda=1$, $g=0$, $\eta\ge0$, and constant initial data $\phi=\chi=1$, $\phi_t=\chi_t=0$. Choose the modulus as in Theorem~\ref{thm:discrete-response}. At $\varepsilon=0$ the common field register $q$ remains spatially constant. Put $q_0=1/\delta\in\mathbb Z$ and $D=2^{14}J^{10}$. The arguments of the rounding operations are $q^3/D$ in the kick and $q_0-q_0^3/(2D)$ at the backward Taylor level. Neither is a half-integer. Otherwise a nonzero integer cube would have $2$-adic valuation $13$ or $14$, whereas that valuation must be divisible by three. Both arguments lie in $(2D)^{-1}\mathbb Z$, so each is at least $1/(2D)$ from every half-integer.

On a fixed interval the symmetric trajectory has $|q|\le C/\delta$. Taking $\varepsilon=h^{13}$ changes either rounding argument on this trajectory by at most $C|\varepsilon|/\!h^2=O(h^{11})$, below $1/(2D)$ for all sufficiently small $h$. The two initial levels and every subsequent kick then agree with the symmetric run by induction. Thus $v_{h,\varepsilon}=0$, whereas $(v_1)_{tt}(0)=-u_0(0)^3/2\ne0$. Second-order accuracy for the full field can coexist with complete loss of its scaled antisymmetric response.
\end{example}

\subsection{Amplitude, energy and superposition}

For the limiting comparisons let $v^n=v_{h,\varepsilon}^n$ and $d_t^0v^n=(v^{n+1}-v^{n-1})/(2\tau)$. At interior times define
\begin{equation}\label{eq:quad}
 E_{v,\mathrm{quad}}^n=\frac h2\sum_j
 \left(|d_t^0v_j^n|^2+|D_hv_j^n|^2+2\eta|v_j^n|^2\right).
\end{equation}
This is the quadratic energy of the free antisymmetric branch. The coupled potential also includes quartic terms.
For two initial packets $L$ and $R$, let $v_{L+R}^n,v_L^n,v_R^n$ be the antisymmetric integer-lift fields for the two-packet and one-packet initial data, evolved on the same grid. The quantity
\begin{equation}
 C_v(n\tau)=\norm{v_{L+R}^n-v_L^n-v_R^n}_h
 \label{eq:collision-v-excess}
\end{equation}
measures the departure from superposition. Subtraction precedes the norm, so the relative phase of the responses matters.

\begin{corollary}\label{cor:response}
Under Theorem~\ref{thm:discrete-response}, as $h,|\varepsilon|\to0$ subject to~\eqref{eq:joint} with $\varepsilon\ne0$,
\begin{align*}
 \frac{\max_n\|v^n\|_h}{|\varepsilon|}
 &\longrightarrow \max_{0\le t\le T}\|v_1(t)\|_{L^2},\\
 \frac{\max_n E_{v,\mathrm{quad}}^n}{\varepsilon^2}
 &\longrightarrow \max_{0\le t\le T}\frac12\int_0^\ell
 \bigl(|(v_1)_t|^2+|(v_1)_x|^2+2\eta |v_1|^2\bigr)\,dx .
\end{align*}
The energy maximum uses interior times. If the hypotheses hold for all three packet runs, $\max_n C_v(t_n)/|\varepsilon|$ tends to the maximum $L^2$ norm of $v_1^{L+R}-v_1^L-v_1^R$ on $[0,T]$.
\end{corollary}
\begin{proof}
Divide~\eqref{eq:discrete-first-variation-bound} by $|\varepsilon|$. The centered velocity is the average of the two adjacent staggered velocities. For the exact samples this average differs from the velocity at the central time by $O(\tau^2)$. Forward differences of the smooth sampled field converge uniformly to its spatial derivative. The discrete norms and quadratic energies therefore differ from the corresponding continuum quantities at the sampled times by $o(1)$ uniformly in time, using uniform convergence of the spatial Riemann sums. The time grids become dense, so continuity gives the limits of the maxima. Subtracting the three scaled fields before taking norms gives the last claim.
\end{proof}

For $\eta\ge0$ and $u_0(0)\not\equiv0$ the first two limits are positive because $(v_1)_{tt}(0)=-u_0(0)^3/2$. For initial symmetric displacements $G_L,G_R$, the second time derivative of the field difference $v_1^{L+R}-v_1^L-v_1^R$ is $-3G_LG_R(G_L+G_R)/2$ at zero. Wherever this product is nonzero, the two packets already generate a joint response at small positive times.

\section{Numerical experiments}
\label{sec:numerics}

\subsection{Arithmetic and error measurements}

The simulations implement \eqref{eq:rounded-force} and~\eqref{eq:new-update} with exact rational coefficients and Python arbitrary-precision integers. The main experiments use
\begin{equation*}
 \nu=\frac12,\qquad \delta=\frac{h^4}{64},\qquad N=2^{61}-1.
\end{equation*}
We change $\delta$ in the joint refinement experiment and use smaller moduli in the inversion and support tests. We sample smooth initial data in floating point and round both levels according to~\eqref{eq:analytic-taylor-initialization}. The automaton then evaluates every force in integer arithmetic. We compare the modular and unrestricted trajectories at every step. All trajectories used for error measurements remain in the centered intervals.

Errors are measured on the sampled grid with the norms of Section~\ref{subsec:discrete-wave-energy}. Unless a final-time error is specified, a reported error is the maximum over all stored times. In the exact-solution test the time-difference error is
\begin{equation*}
 \max_{1\le n\le n_T}\left\|
 \frac{W^n-W^{n-1}}{\tau}
 -\frac{U_h^n-U_h^{n-1}}{\tau}\right\|_h.
\end{equation*}
The observed order for an error $e_h$ is $\log_2(e_h/e_{h/2})$.

For interior times define a discrete approximation to the continuum energy
\begin{equation}
 H_h^n=h\sum_j\left[
 \frac12\left|\frac{W_j^{n+1}-W_j^{n-1}}{2\tau}\right|^2
 +\frac12|D_hW_j^n|^2+V(W_j^n)\right].
 \label{eq:numerical-energy-diagnostic}
\end{equation}
For $H_h^1>0$ we measure its variation by $\max_{1\le n<n_T}|H_h^n-H_h^1|/H_h^1$. For the antisymmetric field we also compute~\eqref{eq:quad}.

For $k=2\pi m/\ell$ with $-J/2\le m<J/2$, define $\widehat W_a^n(k)=\sum_j W_{a,j}^n\exp(-ikx_j)$. The normalized power in modes with $|kh|>\pi/2$ is
\begin{equation}
 A_{\rm UV}^n=
 \frac{(h/J)\sum_{a,\,|kh|>\pi/2}|\widehat W_a^n(k)|^2}
      {h\sum_{a,j}|W_{a,j}^0|^2}.
 \label{eq:absolute-uv-power}
\end{equation}
The initial total field power is positive in these experiments, even when $v$ starts at zero. For nonzero $v$ we also measure the fraction of its own power in these modes.

\subsection{Convergence to an exact nonlinear traveling wave}
\label{subsec:numerical-cn}

For Proposition~\ref{prop:quartic-cn-wave} take $\ell=8$, $A=\alpha=1$ and $T=4$. Table~\ref{tab:cn-convergence} gives successive $H_h^1$ orders of $1.977$, $2.015$ and $2.042$. The scaled final errors in Figure~\ref{fig:cn-convergence} show how the leading displacement error varies across one spatial period.

\begin{table}[htbp]
\caption{Maximum errors against the exact nonlinear traveling wave over $0\le t\le4$. The last column is the observed $H_h^1$ order.}
\label{tab:cn-convergence}
\centering
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrr}
\toprule
$J$ & $h$ & $L_h^2$ & $H_h^1$ & Time difference & Order\\
\midrule
32 & 0.25000 & $1.005\times10^{-2}$ & $1.421\times10^{-2}$ & $1.575\times10^{-2}$ & --\\
64 & 0.12500 & $2.612\times10^{-3}$ & $3.611\times10^{-3}$ & $4.003\times10^{-3}$ & 1.977\\
128 & 0.06250 & $6.492\times10^{-4}$ & $8.933\times10^{-4}$ & $1.001\times10^{-3}$ & 2.015\\
256 & 0.03125 & $1.577\times10^{-4}$ & $2.169\times10^{-4}$ & $2.433\times10^{-4}$ & 2.042\\
\bottomrule
\end{tabular}
\endgroup

\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{convergence.pdf}
\caption{Convergence to the exact nonlinear traveling wave with $\tau=h/2$ and $\delta=h^4/64$. The left panel shows maximum displacement and time-difference errors against the analytic solution. The right panel shows final displacement errors divided by $h^2$.}
\label{fig:cn-convergence}
\end{figure}

We also evolve the unrounded recurrence from the same smooth data. Its maximum $L_h^2$ difference from the integer trajectory decreases from $8.60269\times10^{-4}$ to $1.15657\times10^{-6}$ over the four meshes. This difference isolates the combined contribution of initial quantization and force rounding. The relative energy variation falls from $2.52000\times10^{-4}$ to $1.11421\times10^{-6}$.

\subsection{Comparison with an independent coupled-field solver}

A separate test uses $\ell=8$, $T=2$, and
\begin{equation*}
 (m_\phi^2,m_\chi^2,\eta,\lambda_\phi,\lambda_\chi,g)
 =\left(\tfrac14,\tfrac12,\tfrac14,\tfrac3{10},\tfrac1{10},\tfrac1{10}\right).
\end{equation*}
Writing $k_0=2\pi/8$, the initial fields are
$\phi_0=0.4\cos(k_0x)+0.1\cos(2k_0x)$,
$\chi_0=0.3\sin(k_0x)$, with velocities
$\dot\phi_0=0.15\sin(k_0x)$ and $\dot\chi_0=-0.1\cos(k_0x)$.
The integer run uses $J=128$. We restrict the finer reference fields to this grid at the integer sampling times. The reference evaluates spatial derivatives by Fourier collocation and integrates the resulting first-order system with DOP853.

The maximum integer-to-reference $L_h^2$ field error is $1.04605\times10^{-4}$ and the final error is $7.45965\times10^{-5}$. For reference solutions on $256$ and $512$ spatial sites, the maximum difference over time in the same field norm is below $2\times10^{-14}$. Tightening the relative and absolute tolerances from $(2\times10^{-12},2\times10^{-13})$ to $(3\times10^{-13},3\times10^{-14})$, while halving the maximum time step, also changes the reference by less than $2\times10^{-14}$.

\subsection{Massless and massive branches under refinement}
\label{subsec:numerical-spectra}

Set both bare masses and all quartic couplings to zero, choose $\eta=1/2$, and take $\ell=32$, $T=16$. The continuum branches have squared masses $0$ and $1$. Each branch is initialized separately with amplitude $0.15$ per Fourier component, modes $m=1,\ldots,4$ for $u$ and $m=0,\ldots,4$ for $v$, and the corresponding continuum traveling-mode velocities. The grids are $J=128,256,512$. At the coarsest grid the largest linear lattice parameter is $4\nu^2+\tau^2=1.015625$, well inside the upper stability boundary $4$.

Each complex Fourier coefficient gives a time series $y_n$. We first fit $y_{n+1}+y_{n-1}=2\cos(\omega\tau)y_n$ by least squares. Using the resulting frequency $\omega_*$, we search $[0.9\omega_*,1.1\omega_*]$ for the best fit of $a\cos(\omega t)+b\sin(\omega t)$, optimizing the complex coefficients $a,b$ at each trial frequency. We repeat the fit on each half of the interval to measure sensitivity to the observation window. The lowest massless mode completes only half a period over $T=16$.

\begin{table}[htbp]
\caption{Dispersion parameters obtained by temporal sinusoid fitting. For each branch, the frequencies are fitted to $\omega^2=m_{\rm fit}^2+c_{\rm fit}^2k^2$ over the stated modes. The last column is the maximum relative difference from the continuum frequency among those modes.}
\label{tab:speeds}
\centering
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rcrrr}
\toprule
$J$ & Branch & $m_{\rm fit}^2$ & $c_{\rm fit}$ & Max. rel. error\\
\midrule
128 & $u$ & 0.00009977 & 0.99951711 & $4.178\times10^{-4}$\\
128 & $v$ & 1.00160745 & 1.00086504 & $8.703\times10^{-4}$\\
256 & $u$ & 0.00004223 & 0.99977748 & $2.020\times10^{-4}$\\
256 & $v$ & 1.00035280 & 1.00011615 & $1.782\times10^{-4}$\\
512 & $u$ & 0.00001288 & 0.99993124 & $6.311\times10^{-5}$\\
512 & $v$ & 1.00008799 & 1.00001936 & $4.499\times10^{-5}$\\
\bottomrule
\end{tabular}
\endgroup

\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{spectroscopy.pdf}
\caption{Frequencies fitted to the integer trajectories at $J=512$ and speed errors under refinement. The curves on the left are the continuum relations $\omega=|k|$ and $\omega=\sqrt{1+k^2}$.}
\label{fig:spectroscopy}
\end{figure}

Table~\ref{tab:speeds} and Figure~\ref{fig:spectroscopy} show both speeds approaching one. At $J=512$ the maximum relative differences from the unrounded lattice frequencies in~\eqref{eq:stable-reference-dispersion} are $1.22\times10^{-5}$ for $u$ and $4.88\times10^{-6}$ for $v$. The largest relative frequency differences between the two half intervals are $8.41\times10^{-7}$ and $2.11\times10^{-6}$. Lattice dispersion alone can give a nonzero intercept in this fit. Indeed, for $\mu=0$ the leading correction in~\eqref{eq:reference-expansion} is $(\nu^2-1)h^2k^4/12$. Regressing on $1,k^2$ over several positive wave numbers absorbs part of this curvature into the constant term.

\subsection{Interaction of two wave packets}
\label{subsec:numerical-collision}

Take $\ell=32$, $T=12$, $\eta=1/4$, $\lambda=1/5$, $g=1/10$, and $\lambda_\phi=\lambda+\varepsilon$, $\lambda_\chi=\lambda-\varepsilon$. Both bare masses vanish. For the initial symmetric field define
\begin{equation*}
 G(z)=0.6\exp[-z^2/(2\cdot1.6^2)]\cos(\pi z/4),
\end{equation*}
and let $G_L,G_R$ be its periodic sums centered at $10$ and $22$. The computation uses shifts $-\ell,0,\ell$, giving an absolute truncation error below $10^{-140}$ on $[0,\ell]$. We prescribe
\begin{equation*}
 u(0)=G_L+G_R,\quad u_t(0)=-G_L'+G_R',\quad
 v(0)=v_t(0)=0.
\end{equation*}
The two species start with the same field registers. Their initial increments include the acceleration term in~\eqref{eq:analytic-taylor-initialization}.

The principal case has $\varepsilon=0.1$, $J=512$. Matched left-only and right-only runs use the same model, grid, and initialization rule. Additional runs use $\varepsilon=0.05$, $0.025$, $0$, and $-0.1$, a linear control, and grids $J=256$ and $1024$ for the principal parameter. Single-packet controls are computed at all three meshes for $\varepsilon=0.1$, and at $J=512$ for each of the three positive asymmetries. The nonlinear forces act at every time step.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{collision.pdf}
\caption{Interacting packets for $\varepsilon=0.1$, $J=512$. The antisymmetric field starts from zero. The lower panels compare the single-packet responses and the difference between the two-packet solution and their sum.}
\label{fig:collision}
\end{figure}

The symmetric nonlinear run and the linear control retain $v=0$ exactly. Reversing the sign of $\varepsilon=0.1$ interchanges the entire two-species register histories. In Figure~\ref{fig:collision}, the maximum $\|v\|_h$ is $0.06697$ with both packets and $0.02384$ with either packet alone. The maximum of $C_v$ is $0.04402$. Since the Gaussian tails overlap already at $t=0$, the interaction has no sharply defined onset.

\begin{table}[htbp]
\caption{Antisymmetric response from symmetric initial data at $J=512$. Energy maxima use interior times. The entry $C_v=0$ at $\varepsilon=0$ follows from exchange symmetry.}
\label{tab:epsilon}
\centering
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrr}
\toprule
$\varepsilon$ & $\max\|v\|_h$ & $\max E_{v,\mathrm{quad}}$ & $\max C_v$\\
\midrule
0.000 & $0$ & $0$ & $0$\\
0.025 & $1.6674\times10^{-2}$ & $2.3514\times10^{-4}$ & $1.1046\times10^{-2}$\\
0.050 & $3.3356\times10^{-2}$ & $9.4014\times10^{-4}$ & $2.1975\times10^{-2}$\\
0.100 & $6.6969\times10^{-2}$ & $3.7755\times10^{-3}$ & $4.4017\times10^{-2}$\\
\bottomrule
\end{tabular}
\endgroup

\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{epsilon_scaling.pdf}
\caption{Parameter scaling in the integer runs at $J=512$. The dashed lines have slopes one and two on logarithmic axes.}
\label{fig:epsilon}
\end{figure}

Least-squares fits on logarithmic axes for the three positive values in Table~\ref{tab:epsilon} give slopes $1.00294$ for the amplitude, $2.00254$ for the quadratic energy and $0.99728$ for $C_v$ (Figure~\ref{fig:epsilon}). These fits describe a fixed grid. Corollary~\ref{cor:response} concerns a joint limit. Table~\ref{tab:joint} tests the underlying estimates for the field and its time derivative. At fixed $\varepsilon=0.1$, the maximum difference of the full fields on successive grids decreases by a factor of $4.08$ (Table~\ref{tab:collision-refinement}).

\begin{table}[htbp]
\caption{Mesh comparison for $\varepsilon=0.1$. The fine trajectory is restricted to the coarse space-time grid. Entries are maximum $L_h^2$ differences. The last column compares the fields inside the norm in~\eqref{eq:collision-v-excess}.}
\label{tab:collision-refinement}
\centering
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{crrr}
\toprule
Grid pair & Full field & $v$ field & $v$ excess field\\
\midrule
256 / 512 & $7.3551\times10^{-3}$ & $2.9502\times10^{-3}$ & $2.0567\times10^{-3}$\\
512 / 1024 & $1.8043\times10^{-3}$ & $2.7704\times10^{-4}$ & $1.4930\times10^{-4}$\\
\bottomrule
\end{tabular}
\endgroup

\end{table}

In Figure~\ref{fig:stability} the maximum normalized high-frequency power \eqref{eq:absolute-uv-power} is $1.66090\times10^{-8}$, $1.40688\times10^{-10}$, and $1.19164\times10^{-12}$ on the three meshes. The relative variation of~\eqref{eq:numerical-energy-diagnostic} is $6.69687\times10^{-4}$, $2.17089\times10^{-4}$, and $4.32243\times10^{-5}$. At $J=1024$, the maximum high-frequency fraction within $v$ for $t\ge1$ is $7.17703\times10^{-10}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{stability.pdf}
\caption{Energy variation and high-frequency power for the principal collision under refinement. The energy variation is measured relative to the first interior energy sample. The high-frequency power is normalized by the initial total field power and includes both fields.}
\label{fig:stability}
\end{figure}

\FloatBarrier
\subsection{Fixed and decreasing coupling differences}

We solve~\eqref{eq:first-order-generated-field} together with the background $u_0$ by Fourier collocation and DOP853 on $512$ sites. A separate integration of the full continuum equations gives $v_\varepsilon$ at each positive coupling difference. For $\varepsilon=0.1$, changing the full reference grid from $256$ to $512$ sites changes the fields by at most $1.6\times10^{-13}$ in the sampled $L^2$ norm. Tightening the tolerances and halving the maximum time step for $u_0,v_1$ changes these fields by at most $2.1\times10^{-14}$.

\begin{table}[htbp]
\caption{Maximum errors at $J=512$ and $\delta=h^4/64$. The fields $v_\varepsilon$ and $v_1$ denote numerical continuum solutions sampled on this grid. The last column compares the scaled integer field directly with the first variation.}
\label{tab:source-response}
\centering
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrr}
\toprule
$\varepsilon$ & $\max\|v_\varepsilon/\varepsilon-v_1\|_h$ & $\max\|v_{h,\varepsilon}-v_\varepsilon\|_h$ & $\max\|v_{h,\varepsilon}/\varepsilon-v_1\|_h$\\
\midrule
0.100 & $5.5336\times10^{-3}$ & $3.0239\times10^{-4}$ & $6.0424\times10^{-3}$\\
0.050 & $1.3741\times10^{-3}$ & $3.3135\times10^{-4}$ & $6.9292\times10^{-3}$\\
0.025 & $3.4296\times10^{-4}$ & $7.5621\times10^{-4}$ & $3.0244\times10^{-2}$\\
\bottomrule
\end{tabular}
\endgroup

\end{table}

The difference of the numerical continuum solutions in the second column of Table~\ref{tab:source-response} decreases with fitted exponent $2.00605$, consistent with the quadratic upper bound in Proposition~\ref{prop:first-variation} (Figure~\ref{fig:source-response}). The last column behaves differently. At fixed resolution, reducing $\varepsilon$ from $0.1$ to $0.025$ increases the error of the scaled integer response by a factor of five.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{source_response.pdf}
\caption{Continuum first-variation test. The left panel compares $\|v_\varepsilon/\varepsilon\|_h$ with $\|v_1\|_h$. The right panel plots $\max_t\|v_\varepsilon/\varepsilon-v_1\|_h$ against $\varepsilon$, with an observed exponent close to two.}
\label{fig:source-response}
\end{figure}

Now let $\varepsilon=h/2$ and $\delta=h^5/64$, keeping $\tau=h/2$. After division by $|\varepsilon|$, all three terms in~\eqref{eq:discrete-first-variation-bound} are $O(h^2)$. Restrict the same numerical first variation and its time derivative to the common grid points and times. Table~\ref{tab:joint} shows the resulting errors. The consecutive orders in $H_h^1$ are $2.03$ and $2.02$. The corresponding velocity errors decrease by factors of $3.89$ and $4.13$.

\begin{table}[htbp]
\caption{Joint refinement for two packets. The field error compares $v_{h,\varepsilon}/\varepsilon$ with $v_1$. The velocity error compares its centered time difference with $(v_1)_t$ at interior times. Each entry is a maximum over time.}
\label{tab:joint}
\centering
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrr}
\toprule
$J$ & $h$ & $\varepsilon$ & Field $L_h^2$ & Field $H_h^1$ & Velocity $L_h^2$\\
\midrule
128 & 0.25 & 0.125 & $3.5233\times10^{-2}$ & $8.8114\times10^{-2}$ & $8.1273\times10^{-2}$\\
256 & 0.125 & 0.0625 & $7.8641\times10^{-3}$ & $2.1602\times10^{-2}$ & $2.0889\times10^{-2}$\\
512 & 0.0625 & 0.03125 & $1.9647\times10^{-3}$ & $5.3135\times10^{-3}$ & $5.0538\times10^{-3}$\\
\bottomrule
\end{tabular}
\endgroup

\end{table}

\FloatBarrier
\subsection{Reversal and spatial support}

The arithmetic tests cover $1932$ rational rounding cases including ties, oddness of edge forces, and polynomial numerators with $91$ digits. A two-field system with modulus $257$ is evolved for $37$ steps and then inverted for $37$ steps, with exact recovery even though modular wrapping is allowed. In a separate $129$-site support test, the modulus is $65537$, $h=1$, $f=0$, and the initial field register is $512$ at one site and zero elsewhere, with zero initial memory. Over $40$ steps no nonzero register lies outside the radius-$n$ classical cone, and the inverse recovers the initial configuration exactly.

The support radius after the final step is $23$, compared with the upper bound $40$ (Figure~\ref{fig:causal-support}). This test follows the classical registers. The operator bound of Corollary~\ref{thm:pairwisecone} applies to all local matrices.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{causal_support.pdf}
\caption{Exact register support in the compact-perturbation experiment. Dashed lines show the one-cell-per-step support bound, corresponding to speed $2$ in the physical units used here. The continuum cone has unit speed in the limiting equation.}
\label{fig:causal-support}
\end{figure}

All $9864$ transitions in the $30$ stored integer trajectories agree with both the forward and inverse rules. For the three runs in Table~\ref{tab:joint} we also recomputed the centered velocities by averaging adjacent scaled increment registers. The resulting errors agree to the digits shown.
\FloatBarrier

\section{Conclusion}

For the rounded recurrence with either Taylor initialization and fixed $\tau/h\in(0,1)$, the condition $\delta=O(h^4)$ is sharp for second-order accuracy across all smooth problems before modular wrap. If $|\varepsilon|\asymp h$, Theorem~\ref{thm:discrete-response} bounds the error in $v_{h,\varepsilon}/\varepsilon$ by $O(h)$ at this spacing and by $O(h^2)$ for $\delta=O(h^5)$. More generally, when $|\varepsilon|\asymp h^\beta$ with $\beta>0$, taking $\delta=O(h^{4+\beta})$ gives a scaled error of $O(h^{2\beta}+h^2)$. The two terms come from the nonlinear response and the discretization, respectively.

Locality imposes a separate constraint. A change in how the same two edge forces are rounded can enlarge the one-step operator support without changing the order of the continuum error. Mixed differences identify the precise source of that enlargement. The field estimates concern diagonal observables, which commute at all times under permutation dynamics. The propagation results also apply to operators that change configurations.

\appendix
\section{Bounded integer waves at Courant number one}\label{sec:free}

For $\nu=1$ and $f=0$ the edge arguments are integers. On a ring the unrestricted scalar recurrence becomes
\begin{equation}\label{eq:free}
 Q_j^{n+1}=Q_{j+1}^n+Q_{j-1}^n-Q_j^{n-1}.
\end{equation}
The strict energy inequality of Section~\ref{sec:controlled-wave-limit} degenerates at this endpoint. The traveling waves of the free recurrence~\cite{tHooft2013Duality} give a direct criterion for boundedness.

\begin{proposition}\label{prop:global-nowrap-free-family}
Let $d_j=Q_j^0-Q_{j-1}^{-1}$. The solution of~\eqref{eq:free} is bounded for $n\ge0$ if and only if
\begin{equation}\label{eq:orbit}
 \sum_{j\in O}d_j=0
 \quad\text{for each orbit $O$ of $j\mapsto j+2$ on $\Z/J\Z$.}
\end{equation}
Equivalently, the solution is $J$-periodic in time and has the form
\[
 Q_j^n=a_{j-n}+b_{j+n}
\]
for integer-valued $J$-periodic sequences $a,b$. If $B=\|a\|_\infty+\|b\|_\infty$, any odd $N\ge3$ with $N>4B$ accommodates all field and increment registers for all integer times.
\end{proposition}

\begin{proof}
Write $d_j^n=Q_j^n-Q_{j-1}^{n-1}$. Equation~\eqref{eq:free} gives $d_j^{n+1}=d_{j+1}^n$. Summing on the other family of characteristics yields
\[
 Q_j^{n+J}-Q_j^n
 =\sum_{m=1}^J d_{j+m}^{n+m}
 =\sum_{m=1}^J d_{j+2m}^n .
\]
This sum repeats every $J$ steps. At $n=0$ it is the orbit sum multiplied by $\gcd(2,J)$. A nonzero sum gives linear growth along a subsequence. If~\eqref{eq:orbit} holds, the sums vanish at every time, giving periodicity.

Condition~\eqref{eq:orbit} also permits the construction of an integer sequence $b$ by solving $b_j-b_{j-2}=d_j$ around each orbit. Choose one value freely on each orbit and set $a_j=Q_j^0-b_j$. Then $a_{j-n}+b_{j+n}$ agrees with both prescribed levels and satisfies~\eqref{eq:free}, hence equals $Q_j^n$ for all $n$. Conversely this representation gives $|Q_j^n|\le B$ and $|P_j^n|\le2B$, proving boundedness and the modulus claim.
\end{proof}

For odd $J$, condition~\eqref{eq:orbit} simply requires zero total increment. For even $J$, the two parity classes impose separate conditions. Their difference detects linear growth of the alternating mode at the upper endpoint of the stability interval.

\section*{Declarations}
\begingroup\small
\noindent\textbf{Funding.} Northeastern University supported this work under grant 10011345052601.

\noindent\textbf{Competing interests.} The author declares no competing interests.

\noindent\textbf{Data and code availability.} The supplied code generates all trajectories, tables and figures. See \texttt{README.md} for instructions.

\noindent\textbf{Use of AI-assisted tools.} ChatGPT assisted with proofreading, language editing, mathematical review, proof writing and numerical code.

\endgroup
\printbibliography
\end{document}